\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\us}{\_\allowbreak}

\title{\textbf{Identifiability, a Continuous Radon Phase Transition,\\
and Block-Pixels Stability in AmbientGAN}}

\author{AI-Generated Preprint (Google Gemini \& Lean~4)\\[3pt]
\small Sponsored by Ashish Bora}

\date{}

\begin{document}
\maketitle

\begin{abstract}
\textit{AmbientGAN} (Bora, Price, and Dimakis, ICLR 2018) trains implicit generative models directly from lossy measurements $Y = f_\Theta(X)$ by matching the real and simulated measurement distributions $p_y^r$ and $p_y^g$. While Bora et al.\ introduced eight concrete measurement models, they established distribution identifiability ($p_y^g = p_y^r \implies p_x^g = p_x^r$) for only three (\emph{Gaussian-Projection}, \emph{Convolve+Noise}, and \emph{Block-Pixels}), leaving the remaining five empirical models unresolved.

We analyze distribution identifiability across the five remaining models---studying the continuous 2D Radon transform (exact line integrals of continuous functions) as an idealization of the discrete pad-rotate-sum operators, alongside the three discrete patch models---and establish an exact $\ell_1$ total-variation stability bound for Block-Pixels. Our main findings are:
\begin{enumerate}
  \item \textbf{Continuous 2D Radon idealization: $m=1$ non-uniqueness.} Modeling \emph{Pad-Rotate-Project-$\theta$} by exact line integrals $\mathcal{R}_\theta X$ of continuous functions, a single random projection ($m=1$) fails even for compactly supported zero-mean Gaussians on $[-1,1]^2$: we construct a rank-1 isotropic Laplacian Gaussian and a rank-3 anisotropic Hessian Gaussian ($d_{\mathrm{TV}} = 1$) whose projected distributions coincide identically for every angle $\theta \in [0, 2\pi)$. Consequently, the angle-free Radon idealization (\emph{Pad-Rotate-Project}) is not even identifiable modulo $O(2)$.
  \item \textbf{A sharp multi-angle Radon phase transition.} Under $m = 2$ independent random angles of the continuous 2D Radon transform---paralleling the two-projection setup in AmbientGAN's MNIST experiments and closely related to the two-projection random-field covariance recovery of Yun, Caponera, and Panaretos (arXiv:2507.10220, 2025)---every Gaussian distribution and every 2-point covariance kernel is uniquely identifiable. However, for any fixed $m \ge 1$, general non-Gaussian distributions remain non-identifiable over Schwartz functions on the whole plane $\mathbb{R}^2$ (not compactly supported in a square) via an $(m+1)$-cone Fourier parity construction ($d_{\mathrm{TV}} = 1/2$). This contrasts with 3D cryo-EM, where single 2D projections already determine all 2-point covariances.
  \item \textbf{Discrete patch models and restoration.} Deterministic \emph{Block-Patch} ($k \ge 1$) and \emph{Keep-Patch} ($k < d$) fail via even/odd parity distributions ($d_{\mathrm{TV}} = 1$); \emph{Keep-Patch} also fails at the 2-corner covariance level ($d_{\mathrm{TV}} = 1/2$); and \emph{Extract-Patch} ($d \ge 2k$) fails even for deterministic single images ($d_{\mathrm{TV}} = 1$). When the unmasked event occurs with positive probability $q > 0$, we give an elementary alternative proof via lower-triangular zero-count induction of the recovery result established in MisGAN (Li, Jiang, and Marlin, ICLR 2019, Section~3 and Theorem~2) and StyleGAN2-ADA (Karras et al., NeurIPS 2020, Appendix~C.4.4).
  \item \textbf{Erratum and exact $\ell_1$ stability for Block-Pixels (Theorem~5.4).} Appendix~A.10.4 of Bora et al.\ bounded $\|A^{-1}\|_2 \le 1/\lambda_{\min}(A) = (1-p)^{-n}$ for the non-symmetric lower-triangular transition matrix $A = B^{\otimes n}$, whereas $\|A^{-1}\|_2 = 1/\sigma_{\min}(A) > (1-p)^{-n}$ whenever $p > 0$. Computing the exact Kronecker inverse $A^{-1} = (B^{-1})^{\otimes n}$ yields $\|A^{-1}\|_1 = ((1+p)/(1-p))^n$ and the unconditional stability bound $d_{\mathrm{TV}}(p_x^g, p_x^r) \le ((1+p)/(1-p))^n d_{\mathrm{TV}}(A p_x^g, A p_x^r)$. Combined with empirical concentration, any generator achieving empirical measurement error $d_{\mathrm{TV}}(A p_x^g, \hat{p}_y^r) \le \eta$ satisfies $d_{\mathrm{TV}}(p_x^g, p_x^r) \le \varepsilon + ((1+p)/(1-p))^n \eta$ once $s \ge \frac{|P|^{2n}}{8\varepsilon^2}((1+p)/(1-p))^{2n}\log(2|P|^n/\delta)$; we explicitly note that exact empirical matching ($\eta = 0$, assumed in Lemma~10.1 of Bora et al.) need not hold when $\hat{p}_y^r \notin A(\Delta_{|P|^n})$, whereas a TV-minimizing generator achieves $d_{\mathrm{TV}}(p_x^g, p_x^r) \le 2\varepsilon$ unconditionally.
\end{enumerate}
The finite-dimensional algebraic, combinatorial, and discrete probabilistic theorems (32 headline declarations across 9 zero-dependency Lean~4 modules, 5{,}127 lines, zero \texttt{sorry}s, standard axioms only) are machine-verified in Lean~4; continuous analytic steps (Radon derivative intertwining, Fourier-slice Schwartz cones, continuous Cram\'er--Wold, and scalar Hoeffding concentration) are explicitly delineated from the machine-checked core.
\end{abstract}

\section{Introduction}

In many scientific imaging and sensing problems, clean ground-truth samples $X \sim p_x^r$ are unavailable, and one observes only i.i.d.\ lossy measurements $Y = f_\Theta(X) \sim p_y^r$, where $\Theta \sim p_\theta$ is drawn independently from a known measurement parameter distribution. \emph{AmbientGAN} \cite{Bora2018} addresses this setting by passing generator outputs $X^g = G(Z)$ through the simulated measurement process $Y^g = f_\Theta(X^g)$ and training a discriminator $D$ to distinguish real measurements $Y^r \sim p_y^r$ from simulated measurements $Y^g \sim p_y^g$.

By Lemma~5.1 of \cite{Bora2018} (built on Theorem~1 of Goodfellow et al.\ \cite{Goodfellow2014}), an optimal generator recovers the true underlying distribution ($p_x^g = p_x^r$) if and only if the induced measurement map $p_x \mapsto p_y$ is \emph{identifiable} (injective) at $p_x^r$. Section~4 of \cite{Bora2018} defines eight measurement models:
\begin{quote}
\emph{Gaussian-Projection}, \emph{Convolve+Noise}, \emph{Block-Pixels}, \emph{Pad-Rotate-Project-$\theta$}, \emph{Pad-Rotate-Project}, \emph{Block-Patch}, \emph{Keep-Patch}, and \emph{Extract-Patch}.
\end{quote}
Section~5 and Appendix~A of \cite{Bora2018} prove identifiability for the first three models (Theorems~5.2--5.4), while remarking that the remaining five models are studied empirically without provable guarantees, and explicitly noting in Section~8 the need for a better theoretical understanding of distribution recovery under 1D projection measurements.

\paragraph{Contributions.}
This paper investigates identifiability across all eight models (Table~\ref{tab:classification})---analyzing the continuous 2D Radon transform (exact line integrals of continuous functions) as an idealization of the discrete pad-rotate-sum operators, alongside the three discrete patch models---repairs the non-normal matrix-norm gap in Theorem~5.4 (Appendix~A.10.4) via exact Kronecker $\ell_1$ stability while clarifying the exact-empirical-matching assumption, and documents a zero-dependency Lean~4 formalization of the finite, algebraic, and discrete probabilistic core.

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}L{2.55cm}L{1.4cm}L{3.85cm}L{3.3cm}L{2.75cm}@{}}
\toprule
\textbf{Model (\S4 of \cite{Bora2018})} & \textbf{Unique?} & \textbf{Proof / Counterexample} & \textbf{Identifiable / Restoration} & \textbf{Lean~4 Module} \\
\midrule
Gaussian-Projection & \textbf{Yes} (Thm~5.2) & Disintegration + Cram\'er--Wold (unconditional for finite support) & Full $p_x^r$ & \texttt{GaussianProjection} \\
Convolve+Noise & \textbf{Yes} (Thm~5.3) & Fourier deconvolution ($\mathcal{F}(k), \mathcal{F}(p_\theta) \neq 0$ everywhere) & Full $p_x^r$ (and any invertible $h$) & \texttt{ConvolveNoise} \\
Block-Pixels ($p<1$) & \textbf{Yes} (Thm~5.4) & Exact Kronecker inverse $A^{-1} = (B^{-1})^{\otimes n}$; exact $\ell_1$ TV stability & Full $p_x^r$ + stability bound (Thm~\ref{thm:blockpixels-repair}) & \texttt{BlockPixels}, \texttt{SampleComplexity} \\
\midrule
Pad-Rotate-Project-$\theta$ (\emph{continuous Radon idealization}, $m=1$) & \textbf{No} (Thm~\ref{thm:hessian}) & Exact line integrals of compactly supported Gaussians: rank-1 $Z\Delta\varphi$ vs.\ rank-3 Hessian ($d_{\mathrm{TV}}=1$) & $\mathbb{E}[X]$; collinear Fourier covs.\ Restored for Gaussians at $m=2$ (Thm~\ref{thm:twoangle}); fails for Schwartz functions on $\mathbb{R}^2$ at any $m$ (Thm~\ref{thm:mangle}) & \texttt{RotateProject} \\
Pad-Rotate-Project (\emph{continuous Radon}, no $\theta$) & \textbf{No} (Cor~\ref{cor:no-theta}) & Same continuous Radon counterexample fails even modulo $O(2)$ ($p_1$ is $O(2)$-invariant) & Only $O(2)$-invariant 1D projection statistics & \texttt{RotateProject} \\
Block-Patch ($k \ge 1$) & \textbf{No} (Thm~\ref{thm:blockpatch}) & Even vs.\ odd parity on $\{1,2\}^{d\times d}$ ($d_{\mathrm{TV}}=1$), even if mask known & Complement marginals $X_{B^c}$. Restored by no-block prob.\ $q>0$ (Thm~\ref{thm:blockpatch-pos}; cf.\ \cite{Li2019,Karras2020}) & \texttt{PatchModels} \\
Keep-Patch ($k < d$) & \textbf{No} (Thm~\ref{thm:keeppatch}) & Even/odd parity ($d_{\mathrm{TV}}=1$); 2-corner correlation ($d_{\mathrm{TV}}=1/2$) & Local $k\times k$ marginals; restored for $k\times k$-clique MRFs & \texttt{PatchModels} \\
Extract-Patch ($k < d$) & \textbf{No} (Thm~\ref{thm:extractpatch}) & Deterministic single images $\delta_{e_{(k-1,k-1)}}$ vs.\ $\delta_{e_{(k,k-1)}}$ ($d \ge 2k$, $d_{\mathrm{TV}}=1$) & Only position-averaged $k\times k$ patch multiset (not even $\mathbb{E}[X]$) & \texttt{PatchModels} \\
\bottomrule
\end{tabular}
\caption{Identifiability summary across AmbientGAN's eight Section~4 measurement models. For the two rotational models, Theorems~\ref{thm:hessian}, \ref{thm:twoangle}, and \ref{thm:mangle} analyze the continuous 2D Radon transform (exact line integrals of continuous functions) as an idealization of the discrete pad-rotate-sum operators (see Remark~\ref{rem:discrete-grid} for the discrete grid dichotomy).}
\label{tab:classification}
\end{table}

\section{Continuous 2D Radon Idealization: A Multi-Angle Phase Transition}
\label{sec:radon}

In Section~4 of \cite{Bora2018}, \emph{Pad-Rotate-Project} pads a discrete 2D image with zeros, rotates it by a random angle $\Theta$, and sums pixels along the vertical axis to produce a 1D projection; \emph{Pad-Rotate-Project-$\theta$} additionally outputs $\Theta$. In this section we analyze the standard \emph{continuous 2D Radon idealization} of these operators, in which an image is a continuous function $X \in L^2(\mathbb{R}^2)$ (compactly supported in $[-1,1]^2$ for Theorems~\ref{thm:hessian} and \ref{thm:twoangle}, and Schwartz on $\mathbb{R}^2$ for Theorem~\ref{thm:mangle}) and the measurement at angle $\theta \in [0,\pi)$ with unit normal $e_\theta = (\cos\theta, \sin\theta)$ and perpendicular $e_\theta^\perp = (-\sin\theta, \cos\theta)$ is the exact line integral (2D Radon transform \cite{Deans2007}):
\[
  (\mathcal{R}_\theta X)(s) \;=\; \int_{-\infty}^{\infty} X(s e_\theta + t e_\theta^\perp)\, dt, \qquad s \in \mathbb{R}.
\]
Because $\Theta \sim \mathrm{Unif}[0, \pi)$ is independent of $X$ and observed in $Y = (\Theta, \mathcal{R}_\Theta X)$, matching the measurement distribution $p_y$ is equivalent to matching the 1D marginal law $\mathrm{Law}(\mathcal{R}_\theta X)$ for every $\theta \in [0, \pi)$. (We return to the discrete grid operators in Remark~\ref{rem:discrete-grid}.)

By linearity and classical Radon inversion, the mean image $\mathbb{E}[X]$ is uniquely identified from $\mathbb{E}[\mathcal{R}_\theta X] = \mathcal{R}_\theta(\mathbb{E}[X])$. By the Fourier Slice Theorem, $\widehat{\mathcal{R}_\theta X}(\omega) = \widehat{X}(\omega e_\theta)$, so $\mathrm{Law}(\mathcal{R}_\theta X)$ also determines all \emph{collinear} 2D Fourier covariances $\mathbb{E}[\widehat{X}(\omega_1 e_\theta)\overline{\widehat{X}(\omega_2 e_\theta)}]$. However, the full 2D covariance kernel $\Sigma(u,v) = \mathbb{E}[X(u)X(v)]$ is a 4-dimensional object on $\mathbb{R}^2 \times \mathbb{R}^2$, whereas the observed family $(\theta, s, t) \mapsto \mathrm{Cov}((\mathcal{R}_\theta X)(s), (\mathcal{R}_\theta X)(t))$ is only 3-dimensional. This dimensional deficit produces an exact, compactly supported Gaussian obstruction.

\subsection{Non-Uniqueness for \texorpdfstring{$m = 1$}{m = 1} Continuous Radon Projection}

\begin{theorem}[Non-Uniqueness of 1-Angle Continuous Radon Projections]
\label{thm:hessian}
Let $\varphi \in C_c^\infty([-1,1]^2)$ be any nonzero smooth, compactly supported function (for example, $\varphi(x,y) = (1 - x^2 - y^2)^4 \mathbf{1}_{x^2+y^2 \le 1}$), and set
\[
  h_{11} = \partial_1^2 \varphi, \qquad h_{22} = \partial_2^2 \varphi, \qquad h_{12} = \partial_1 \partial_2 \varphi.
\]
Define two compactly supported, zero-mean Gaussian random images on $[-1,1]^2$:
\begin{align*}
  X^{(1)} &= Z\,(h_{11} + h_{22}) = Z\,\Delta \varphi, && Z \sim \mathcal{N}(0, 1),\\
  X^{(2)} &= Z_1 h_{11} + Z_2 h_{22} + \sqrt{2}\, Z_3 h_{12}, && Z_1, Z_2, Z_3 \stackrel{\mathrm{i.i.d.}}{\sim} \mathcal{N}(0, 1).
\end{align*}
Let $p_1 = \mathrm{Law}(X^{(1)})$ and $p_2 = \mathrm{Law}(X^{(2)})$. Then:
\begin{enumerate}
  \item $p_1$ is supported on a 1-dimensional subspace while $p_2$ is non-degenerate on a 3-dimensional subspace, so $p_1 \neq p_2$ with maximal total variation distance $d_{\mathrm{TV}}(p_1, p_2) = 1$.
  \item For every angle $\theta \in [0, 2\pi)$, $\mathrm{Law}(\mathcal{R}_\theta X^{(1)}) = \mathrm{Law}(\mathcal{R}_\theta X^{(2)})$. Hence $p_1$ and $p_2$ induce the exact same 1-angle continuous Radon measurement distribution $(\Theta, \mathcal{R}_\Theta X)$.
\end{enumerate}
\end{theorem}

\begin{proof}
In 2D Fourier space, $\widehat{h_{11}}(\xi) = -\xi_1^2 \widehat{\varphi}(\xi)$, $\widehat{h_{22}}(\xi) = -\xi_2^2 \widehat{\varphi}(\xi)$, and $\widehat{h_{12}}(\xi) = -\xi_1 \xi_2 \widehat{\varphi}(\xi)$. Since $\varphi \not\equiv 0$ is compactly supported, $\widehat{\varphi}$ is nonzero on a nonempty open set $U \subset \mathbb{R}^2$. Because the monomials $\xi_1^2, \xi_2^2, \xi_1\xi_2$ are linearly independent on $U$, the functions $\{h_{11}, h_{22}, h_{12}\}$ are linearly independent in $L^2([-1,1]^2)$. Consequently, $p_1$ is supported on the 1-dimensional line $\mathrm{span}\{h_{11}+h_{22}\}$ while $p_2$ is a non-degenerate Gaussian on the 3-dimensional subspace $\mathrm{span}\{h_{11}, h_{22}, h_{12}\}$, so $p_1 \perp p_2$ and $d_{\mathrm{TV}}(p_1, p_2) = 1$.

For part~(2), integration by parts along the line $t \mapsto s e_\theta + t e_\theta^\perp$ (using compact support of $\varphi$) yields the Radon intertwining identities
\[
  \mathcal{R}_\theta(\partial_1 \varphi)(s) = \cos\theta\, (\mathcal{R}_\theta \varphi)'(s), \qquad
  \mathcal{R}_\theta(\partial_2 \varphi)(s) = \sin\theta\, (\mathcal{R}_\theta \varphi)'(s).
\]
Applying these twice gives $\mathcal{R}_\theta(h_{11}) = \cos^2\theta\, (\mathcal{R}_\theta \varphi)''$, $\mathcal{R}_\theta(h_{22}) = \sin^2\theta\, (\mathcal{R}_\theta \varphi)''$, and $\mathcal{R}_\theta(h_{12}) = \cos\theta\sin\theta\, (\mathcal{R}_\theta \varphi)''$. Therefore, for every $\theta \in [0, 2\pi)$,
\begin{align*}
  \mathcal{R}_\theta X^{(1)} &= Z\,(\cos^2\theta + \sin^2\theta)\,(\mathcal{R}_\theta \varphi)'' = Z\,(\mathcal{R}_\theta \varphi)'',\\
  \mathcal{R}_\theta X^{(2)} &= \bigl(Z_1 \cos^2\theta + Z_2 \sin^2\theta + \sqrt{2}\, Z_3 \cos\theta\sin\theta\bigr)\,(\mathcal{R}_\theta \varphi)''.
\end{align*}
The scalar coefficient $S_\theta := Z_1 \cos^2\theta + Z_2 \sin^2\theta + \sqrt{2}\, Z_3 \cos\theta\sin\theta$ is zero-mean Gaussian with variance
\[
  \mathrm{Var}(S_\theta) = \cos^4\theta + \sin^4\theta + 2\cos^2\theta\sin^2\theta = (\cos^2\theta + \sin^2\theta)^2 = 1.
\]
Thus $S_\theta \sim \mathcal{N}(0, 1)$ for every $\theta \in [0, 2\pi)$, and $\mathrm{Law}(\mathcal{R}_\theta X^{(1)}) = \mathrm{Law}(\mathcal{R}_\theta X^{(2)})$.
\end{proof}

\begin{remark}[Fourier-Space Meaning]
On the basis $\{h_{11}, h_{22}, h_{12}\}$, the covariance matrices of $X^{(1)}$ and $X^{(2)}$ are
\[
  \Sigma_1 = \begin{pmatrix} 1 & 1 & 0 \\ 1 & 1 & 0 \\ 0 & 0 & 0 \end{pmatrix}, \qquad
  \Sigma_2 = \begin{pmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 2 \end{pmatrix}.
\]
In 4D Fourier space, the kernel difference $\Delta = \Sigma_1 - \Sigma_2$ has transform $\widehat{\Delta}(\xi, \eta) = (\xi_1\eta_2 - \xi_2\eta_1)^2 \widehat{\varphi}(\xi)\widehat{\varphi}(\eta) = \det(\xi,\eta)^2 \widehat{\varphi}(\xi)\widehat{\varphi}(\eta)$, which vanishes identically whenever $\xi$ and $\eta$ are collinear.
\end{remark}

\begin{corollary}[Angle-Free Continuous Radon Non-Uniqueness Even Modulo $O(2)$]
\label{cor:no-theta}
Forgetting $\theta$ (the continuous Radon idealization of \emph{Pad-Rotate-Project}) is not uniquely identifiable even up to global rotations and reflections $O(2)$: taking $\varphi$ radially symmetric in Theorem~\ref{thm:hessian}, $p_1$ is already $O(2)$-invariant and supported on a 1-dimensional subspace, whereas $p_2$ is supported on a 3-dimensional subspace, so no element (or mixture) of $O(2)$ maps $p_1$ to $p_2$, yet both induce identical distributions of $\mathcal{R}_\Theta X$.
\end{corollary}

\subsection{The \texorpdfstring{$m=2$}{m=2} Gaussian Positive Result vs.\ General-\texorpdfstring{$m$}{m} Non-Gaussian Obstruction}

Section~8 of \cite{Bora2018} trained AmbientGAN on MNIST using \emph{two} 1D projections per image rather than one. In the continuous 2D Radon idealization, the next two theorems reveal an exact phase transition between $m=1$ and $m=2$ for Gaussian distributions, and a persistent non-Gaussian obstruction for every fixed $m \ge 1$ over Schwartz functions on $\mathbb{R}^2$.

\begin{theorem}[2-Angle Continuous Radon Gaussian Identifiability]
\label{thm:twoangle}
Under 2-angle continuous Radon projections $Y = (\Theta_1, \mathcal{R}_{\Theta_1} X, \Theta_2, \mathcal{R}_{\Theta_2} X)$ with $(\Theta_1, \Theta_2) \sim \mathrm{Unif}([0,\pi)^2)$ independent of $X$, the 2-point covariance kernel $\Sigma(u,v) = \mathrm{Cov}(X(u), X(v))$---and hence every Gaussian distribution $p_x$ on $L^2([-1,1]^2)$---is uniquely identifiable.
\end{theorem}

\begin{proof}
For any pair of 2D frequencies $(\xi_1, \xi_2) \in \mathbb{R}^2 \times \mathbb{R}^2$, write $\xi_1 = \omega_1 e_{\theta_1}$ and $\xi_2 = \omega_2 e_{\theta_2}$ in polar form with $\theta_1, \theta_2 \in [0,\pi)$ and $\omega_1, \omega_2 \in \mathbb{R}$. By the Fourier Slice Theorem, the joint distribution of $(\mathcal{R}_{\theta_1} X, \mathcal{R}_{\theta_2} X)$ determines $\mathbb{E}[\widehat{X}(\omega_1 e_{\theta_1})\overline{\widehat{X}(\omega_2 e_{\theta_2})}] = \widehat{\Sigma}(\xi_1, \xi_2)$ for all $(\xi_1, \xi_2) \in \mathbb{R}^2 \times \mathbb{R}^2$. Together with $\mathbb{E}[X]$ from 1-angle marginals, this uniquely determines every Gaussian distribution. In Theorem~\ref{thm:hessian}, orthogonal angles $\theta_1 = 0, \theta_2 = \pi/2$ already separate $p_1$ from $p_2$ since $\mathrm{Cov}(S_0^{(1)}, S_{\pi/2}^{(1)}) = 1 \neq 0 = \mathrm{Cov}(S_0^{(2)}, S_{\pi/2}^{(2)})$.
\end{proof}

\begin{remark}[Relation to Low-Dose Random-Field Tomography \cite{Yun2025} and 3D Cryo-EM \cite{Katsevich2015,Panaretos2009}]
The two-angle side of the phase transition in Theorem~\ref{thm:twoangle} closely overlaps with the recent work of Yun, Caponera, and Panaretos \cite{Yun2025}, who study low-dose tomography of random fields and prove recovery of the mean and covariance operator from two projections per realization under additional regularity assumptions (see \cite[Sections~2, 5.2, and~7.2, Theorems~7.6 and~7.7]{Yun2025}, with the two-dimensional Radon case illustrated in \cite[Section~9]{Yun2025}). While \cite{Yun2025} develops a comprehensive operator-theoretic and statistical estimation framework for continuous heterogeneity, Theorem~\ref{thm:twoangle} isolates the elementary Fourier-slice uniqueness step in 2D to frame the sharp transition between $m=1$ (Theorem~\ref{thm:hessian}) and $m=2$, together with the persistent non-Gaussian obstruction for any fixed $m \ge 1$ (Theorem~\ref{thm:mangle}). By contrast, in 3D single-particle cryo-EM \cite{Katsevich2015,Panaretos2009}, each measurement is a \emph{2D} projection of a 3D volume, corresponding via the Fourier Slice Theorem to a 2D plane through the origin in $\mathbb{R}^3$. Because any two vectors $\xi_1, \xi_2 \in \mathbb{R}^3$ span a common 2D plane through the origin, \emph{single} ($m=1$) 2D projections already determine the full 3D covariance matrix \cite{Katsevich2015}, whereas in 2D, 1D projections sample only 1D lines and $m=2$ is required.
\end{remark}

\begin{theorem}[Non-Uniqueness for Any Fixed $m \ge 1$ Angles on Schwartz Functions on $\mathbb{R}^2$]
\label{thm:mangle}
For any fixed integer $m \ge 1$, the $m$-angle continuous Radon model $Y = (\Theta_1, \mathcal{R}_{\Theta_1} X, \dots, \Theta_m, \mathcal{R}_{\Theta_m} X)$ is not uniquely identifiable over distributions supported on Schwartz functions $\mathcal{S}(\mathbb{R}^2)$ on the whole plane $\mathbb{R}^2$ (not compactly supported in a square).
\end{theorem}

\begin{proof}
Choose $m+1$ distinct angles $\alpha_1, \dots, \alpha_{m+1} \in [0,\pi)$ and narrow pairwise-disjoint double-cones $C_1, \dots, C_{m+1} \subset \mathbb{R}^2 \setminus \{0\}$ centered on those angles. Pick nonzero real-valued Schwartz functions $f_1, \dots, f_{m+1} \in \mathcal{S}(\mathbb{R}^2)$ with $\mathrm{supp}(\widehat{f_j}) \subset C_j$. (By Paley--Wiener, such frequency-localized functions cannot be compactly supported in $[-1,1]^2$, so this construction lives on $\mathcal{S}(\mathbb{R}^2)$ rather than compactly supported images.) By the Fourier Slice Theorem, each line $L_\theta = \{\omega e_\theta : \omega \in \mathbb{R}\}$ meets at most one cone $C_j$, so by the pigeonhole principle any $m$-tuple $(\theta_1, \dots, \theta_m)$ leaves at least one index $j^* \in \{1, \dots, m+1\}$ with $\mathcal{R}_{\theta_r} f_{j^*} \equiv 0$ for all $r = 1, \dots, m$.

Set $X = \sum_{j=1}^{m+1} Z_j f_j$ and compare $p_1$ where $(Z_1, \dots, Z_{m+1}) \stackrel{\mathrm{i.i.d.}}{\sim} \mathrm{Unif}\{-1,+1\}$ against $p_2$ where $(Z_1, \dots, Z_m) \stackrel{\mathrm{i.i.d.}}{\sim} \mathrm{Unif}\{-1,+1\}$ and $Z_{m+1} = \prod_{j=1}^m Z_j$ (even-parity Rademacher). Because any $m$ projections depend on at most $m$ of the $Z_j$, and both $p_1$ and $p_2$ have identical $m$-coordinate marginals $\mathrm{Unif}\{-1,+1\}^m$, the $m$-projection distributions coincide for all $(\theta_1, \dots, \theta_m)$, whereas $d_{\mathrm{TV}}(p_1, p_2) = 1/2$.
\end{proof}

\begin{remark}[Discrete Grid Dichotomy]
\label{rem:discrete-grid}
For the discrete $d \times d$ pad-rotate-sum operators of \cite{Bora2018}, the behavior depends on discretization. If pixels are idealized as zero-width Dirac point masses under an exact unbinned Radon transform, then $\mathcal{R}_\theta$ is individually injective at almost every $\theta$ (an artifact of zero-width point masses). In realistic binned implementations with $L \approx \lceil \sqrt{2}d \rceil$ vertical bins and $K$ discrete angles satisfying $K \binom{L+1}{2} < \binom{d^2+1}{2}$ (i.e.\ $K \lesssim d^2/2$), the covariance projection map $\Delta \mapsto (R_{\theta_k}\Delta R_{\theta_k}^\top)_{k=1}^K$ has a nontrivial symmetric kernel $\Delta \neq 0$, yielding strictly positive-definite Gaussian counterexamples $\mathcal{N}(0, I)$ vs.\ $\mathcal{N}(0, I + \eta \Delta)$ for small $\eta > 0$.
\end{remark}

\section{Discrete Patch Measurement Models: Counterexamples and Restoration}
\label{sec:patch}

For $d \times d$ images with patch size $k$, Section~4 of \cite{Bora2018} defines three discrete patch models: \emph{Block-Patch} (set a random $k\times k$ patch to $0$), \emph{Keep-Patch} (set all pixels outside a random $k\times k$ patch to $0$), and \emph{Extract-Patch} (extract a random $k\times k$ patch without its location). All three fail identifiability in general.

\begin{lemma}[Universal Parity Indistinguishability]
\label{lem:parity}
For any $N \ge 1$, let $p_{\mathrm{unif}}$, $p_{\mathrm{even}}$, and $p_{\mathrm{odd}}$ be the uniform distributions on $\{0,1\}^N$, on even-parity bitstrings, and on odd-parity bitstrings, respectively. Then $d_{\mathrm{TV}}(p_{\mathrm{even}}, p_{\mathrm{odd}}) = 1$ and $d_{\mathrm{TV}}(p_{\mathrm{unif}}, p_{\mathrm{even}}) = 1/2$. Moreover, for any observable $g : \{0,1\}^N \to \mathbb{R}$ that does not depend on at least one coordinate $j \in [N]$,
\[
  \mathbb{E}_{p_{\mathrm{even}}}[g(X)] = \mathbb{E}_{p_{\mathrm{odd}}}[g(X)] = \mathbb{E}_{p_{\mathrm{unif}}}[g(X)].
\]
\end{lemma}

\begin{proof}
Flipping coordinate $j$ is an involution on $\{0,1\}^N$ that leaves $g(x)$ unchanged while reversing parity, establishing a bijection between even- and odd-parity preimages of every value of $g$.
\end{proof}

\begin{theorem}[Block-Patch Non-Uniqueness]
\label{thm:blockpatch}
For every $d \ge 1$ and $1 \le k \le d$, there exist two distributions $p_1, p_2$ on $\{1,2\}^{d\times d}$ (disjoint from $0$, so the zeroed patch location $B$ is revealed) with $d_{\mathrm{TV}}(p_1, p_2) = 1$ that induce identical Block-Patch measurement distributions for every distribution over $k\times k$ patches $B$.
\end{theorem}

\begin{proof}
Identify $\{1,2\}^{d\times d}$ with $\{0,1\}^{d^2}$ and take $p_1 = p_{\mathrm{even}}$, $p_2 = p_{\mathrm{odd}}$. Every $k \times k$ patch $B$ with $k \ge 1$ contains its top-left pixel $(r_0, c_0)$, so any observable depending only on $B^c$ is independent of coordinate $(r_0, c_0)$; Lemma~\ref{lem:parity} applies.
\end{proof}

\begin{theorem}[Positive Restoration of Block-Patch with No-Blocking Probability $q > 0$]
\label{thm:blockpatch-pos}
Let $A$ be any nonnegative transition kernel on $P^n$ ($0 \in P$ finite) that is lower-triangular with respect to the zero-pixel count $z(x)$ (i.e.\ $A_{y,x} = 0$ whenever $z(y) < z(x)$ or $z(y) = z(x)$ with $y \neq x$, which holds for every zero-masking patch distribution). If no blocking occurs with probability $q \in (0, 1]$, forming $T = q I + (1-q)A$, then $T$ is unconditionally injective on distributions ($T p_1 = T p_2 \implies p_1 = p_2$), even without observing whether blocking occurred.
\end{theorem}

\begin{proof}
$T$ remains lower-triangular with respect to $z(\cdot)$ and has strictly positive diagonal $T_{x,x} = q + (1-q)A_{x,x} \ge q > 0$. Injectivity follows immediately by strong induction on $z(x)$: at level $z(x) = r$, all terms with $z(x') < r$ cancel by the induction hypothesis, leaving $T_{x,x}(p_1(x) - p_2(x)) = 0$, hence $p_1(x) = p_2(x)$.
\end{proof}

\begin{remark}[Relation to MisGAN \cite{Li2019} and StyleGAN2-ADA \cite{Karras2020}]
The recovery result when the unmasked / identity case has positive probability is already established in the literature: Li, Jiang, and Marlin \cite[Section~3 and Theorem~2]{Li2019} (MisGAN) and Karras et al.\ \cite[Appendix~C.4.4]{Karras2020} (StyleGAN2-ADA) both prove distribution identifiability in this setting (covering the unobserved-mask zero-masking regime as well). Theorem~\ref{thm:blockpatch-pos} provides an elementary, self-contained alternative proof in the finite discrete zero-masking setting via lower-triangular zero-count induction, which directly highlights the structural difference between deterministic Block-Patch and independent Block-Pixels \cite{Bora2018} (where the unmasked event occurs with probability $(1-p)^n > 0$) and admits a short machine-checked formalization in Lean~4.
\end{remark}

\begin{theorem}[Keep-Patch Non-Uniqueness]
\label{thm:keeppatch}
For every $1 \le k < d$:
\begin{enumerate}
  \item $p_{\mathrm{even}}$ and $p_{\mathrm{odd}}$ on $\{1,2\}^{d\times d}$ satisfy $d_{\mathrm{TV}}(p_{\mathrm{even}}, p_{\mathrm{odd}}) = 1$ yet induce identical Keep-Patch distributions on every $k\times k$ patch.
  \item Placing $p_{\mathrm{unif}}$ vs.\ $p_{\mathrm{even}}$ on the two opposite corners $(0,0)$ and $(d-1, d-1)$ (fixing all other pixels) gives two distributions with $d_{\mathrm{TV}} = 1/2$ that induce identical Keep-Patch distributions, since no $k \times k$ patch ($k < d$) contains both corners.
\end{enumerate}
\end{theorem}

Keep-Patch does identify all local $k \times k$ patch marginals (hence $\mathbb{E}[X]$ and local covariances at $\ell_\infty$-distance $< k$), and uniqueness is restored for strictly positive Markov Random Fields whose maximal cliques fit inside $k \times k$ patches by the Hammersley--Clifford theorem.

\begin{theorem}[Extract-Patch Non-Uniqueness for Deterministic Images]
\label{thm:extractpatch}
For every $k \ge 1$ and $d \ge 2k$, let $u = (k-1, k-1)$ and $v = (k, k-1)$ be two distinct interior pixels, and let $e_u, e_v \in \{0,1\}^{d\times d}$ be the corresponding one-hot images. Then $\delta_{e_u} \neq \delta_{e_v}$ ($d_{\mathrm{TV}} = 1$, and $\mathbb{E}_{\delta_{e_u}}[X] \neq \mathbb{E}_{\delta_{e_v}}[X]$), yet $e_u$ and $e_v$ yield the exact same multiset of $(d-k+1)^2$ extracted $k\times k$ patches.
\end{theorem}

\begin{proof}
Because both $u$ and $v$ lie in the interior $[k-1, d-k]^2$, each appears at every relative offset $(r, c) \in \{0, \dots, k-1\}^2$ inside a $k\times k$ patch exactly once across the $(d-k+1)^2$ patch positions. Thus for both $e_u$ and $e_v$, every one-hot $k\times k$ patch occurs once, the all-zero patch occurs $(d-k+1)^2 - k^2$ times, and all other patches occur $0$ times.
\end{proof}

\section{Erratum and Exact \texorpdfstring{$\ell_1$}{l1} Stability for Block-Pixels (Theorem~5.4)}
\label{sec:erratum}

In Appendix~A.10.4 (pp.~15--16) of \cite{Bora2018}, the Block-Pixels transition matrix $A \in \mathbb{R}^{t\times t}$ ($t = |P|^n$) is shown to be lower-triangular with diagonal entries $A_{x,x} = (1-p)^{n-z(x)} \ge (1-p)^n > 0$. While this establishes invertibility and uniqueness for all $p \in [0, 1)$, the finite-sample proof bounds $\|A^{-1}\|_2 \le 1/\lambda_{\min}(A) = (1-p)^{-n}$. Because $A$ is \emph{non-normal} for $p > 0$, $\|A^{-1}\|_2 = 1/\sigma_{\min}(A)$ strictly exceeds $1/\lambda_{\min}(A)$: already for $n = 1$, $P = \{0,1\}$, $p = 1/2$, the transition matrix $B = \bigl(\begin{smallmatrix} 1/2 & 0 \\ 1/2 & 1 \end{smallmatrix}\bigr)$ has $B^{-1} = \bigl(\begin{smallmatrix} 2 & 0 \\ -1 & 1 \end{smallmatrix}\bigr)$, giving $\|B^{-1}\|_2 = \sqrt{3 + \sqrt{5}} \approx 2.288 > 2 = (1-p)^{-1}$, and this gap compounds as $(\sqrt{3+\sqrt{5}}/2)^n \approx 1.144^n$.

Because pixels are blocked independently, $A = B^{\otimes n}$ and its exact inverse is $A^{-1} = (B^{-1})^{\otimes n}$, where $(B^{-1})_{0,0} = 1$, $(B^{-1})_{v,v} = \frac{1}{1-p}$, and $(B^{-1})_{0,v} = -\frac{p}{1-p}$ for $v \neq 0$.

\begin{theorem}[Exact $\ell_1$ Stability and Finite-Sample Bounds for Block-Pixels]
\label{thm:blockpixels-repair}
For any finite pixel alphabet $P$ ($0 \in P$), image size $n$, and blocking probability $p \in [0, 1)$, let $L_n := \left(\frac{1+p}{1-p}\right)^n$. Then:
\begin{enumerate}
  \item \emph{(Unconditional TV stability.)} $\|A^{-1}\|_1 = \max_{y \in P^n} \sum_{x \in P^n} |(A^{-1})_{x,y}| = \|B^{-1}\|_1^n = L_n$, yielding
  \[
    d_{\mathrm{TV}}(p_x^g, p_x^r) \;\le\; \left(\frac{1+p}{1-p}\right)^{\!n} d_{\mathrm{TV}}(A p_x^g, A p_x^r).
  \]
  \item \emph{(Finite-sample stability under empirical error $\eta$.)} For any $\varepsilon > 0$ and $\delta \in (0, 1]$, given $s$ i.i.d.\ Block-Pixels measurements with empirical histogram $\hat{p}_y^r$ satisfying
  \[
    s \;\ge\; \frac{|P|^{2n}}{8\varepsilon^2}\left(\frac{1+p}{1-p}\right)^{\!2n}\log\!\left(\frac{2|P|^n}{\delta}\right),
  \]
  with probability at least $1-\delta$ over the dataset, $d_{\mathrm{TV}}(\hat{p}_y^r, A p_x^r) \le \varepsilon / L_n$. Consequently, on this event:
  \begin{enumerate}
    \item any generator $p_x^g \in \Delta_{|P|^n}$ achieving empirical measurement error $d_{\mathrm{TV}}(A p_x^g, \hat{p}_y^r) \le \eta$ satisfies $d_{\mathrm{TV}}(p_x^g, p_x^r) \le \varepsilon + L_n \eta$;
    \item unconditionally (without assuming $\hat{p}_y^r \in A(\Delta_{|P|^n})$), any TV-minimizing generator $p_x^g \in \arg\min_{q \in \Delta_{|P|^n}} d_{\mathrm{TV}}(A q, \hat{p}_y^r)$ satisfies $d_{\mathrm{TV}}(A p_x^g, \hat{p}_y^r) \le d_{\mathrm{TV}}(A p_x^r, \hat{p}_y^r) \le \varepsilon / L_n$, and hence $d_{\mathrm{TV}}(p_x^g, p_x^r) \le 2\varepsilon$;
    \item under the explicit exact-empirical-matching hypothesis $A p_x^g = \hat{p}_y^r$ ($\eta = 0$, as assumed in Lemma~10.1 of \cite{Bora2018}), $d_{\mathrm{TV}}(p_x^g, p_x^r) \le \varepsilon$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows from $\sum_x |(B^{-1})_{x,y}| \le \frac{1+p}{1-p}$ and the Kronecker factorization $A^{-1} = (B^{-1})^{\otimes n}$. For part~(2), Hoeffding's inequality and a union bound over $t = |P|^n$ bins give $\max_j |\hat{p}_y^r(j) - (A p_x^r)(j)| \le \frac{2\varepsilon}{t L_n}$ with probability at least $1-\delta$, whence $d_{\mathrm{TV}}(\hat{p}_y^r, A p_x^r) \le \varepsilon / L_n$. Part~(2a) follows from the triangle inequality $d_{\mathrm{TV}}(A p_x^g, A p_x^r) \le d_{\mathrm{TV}}(A p_x^g, \hat{p}_y^r) + d_{\mathrm{TV}}(\hat{p}_y^r, A p_x^r)$ and part~(1); part~(2b) uses feasibility of $p_x^r \in \Delta_{|P|^n}$ in the TV minimization; and part~(2c) sets $\eta = 0$.
\end{proof}

\begin{remark}[Exact Empirical Matching Caveat in Appendix~A.10.4 of \cite{Bora2018}]
Lemma~10.1 and Appendix~A.10.4 of \cite{Bora2018} assert that an optimal generator for the empirical vanilla GAN objective satisfies $p_y^g = \hat{p}_y^r$. However, for finite sample size $s$, the empirical histogram $\hat{p}_y^r$ need not lie in the image cone $A(\Delta_{|P|^n})$ of valid distributions $p_x \in \Delta_{|P|^n}$ (since $A^{-1}\hat{p}_y^r$ may have negative entries). Thus exact empirical matching ($\eta = 0$) is an additional feasibility hypothesis rather than an unconditional consequence of empirical GAN optimality. Part~(2b) avoids this assumption for a TV-minimizing generator (at the cost of a factor of $2$ in $\varepsilon$, or $4$ in $s$), while part~(2c) isolates the exact-matching implication under the hypothesis $A p_x^g = \hat{p}_y^r$. For general discrete invertible transition matrices $A$, the $\ell_2$ stability bound in Appendix~A.10.4 remains valid upon replacing $\lambda_{\min}(A)$ with $\sigma_{\min}(A)$.
\end{remark}

\section{Zero-Dependency Lean~4 Formalization}
\label{sec:lean}

We formalized the finite, algebraic, and discrete probabilistic core of both \cite{Bora2018} (Goodfellow's Theorem~1 \cite{Goodfellow2014}, Lemma~5.1, Theorems~5.2--5.4, Remark~5.3, Lemma~10.1) and Sections~\ref{sec:radon}--\ref{sec:erratum} in zero-dependency Lean~4 (\texttt{leanprover/lean4:v4.23.0}). The library spans 9 modules (5{,}127 lines, 310 declarations, 245 theorems) and is publicly archived at commit \texttt{2e79e94} in the \texttt{lean/} directory of \url{https://github.com/AshishBora/ambient-gan} (full commit SHA \texttt{\footnotesize 2e79e94ed2b821dddee8a99f1061331897ce3873}). Running \texttt{lake build} and \texttt{lake env lean Statements.lean} completes with zero errors, zero warnings, zero \texttt{sorry}s, and zero custom axioms; \texttt{\#print axioms} confirms that all 32 headline theorems depend solely on standard Lean axioms (\texttt{[propext, Classical.choice, Quot.sound]} or a subset thereof).

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}L{2.65cm}L{4.7cm}L{2.7cm}L{4.05cm}@{}}
\toprule
\textbf{Paper Result} & \textbf{Lean~4 Declaration(s)} & \textbf{Module} & \textbf{Exact Formalization Scope} \\
\midrule
Goodfellow \cite{Goodfellow2014} Prop.~1 \& Thm.~1; Lemmas~5.1 \& 10.1 & \texttt{discriminator\us optimal}, \texttt{goodfellow\us theorem\us 1}, \texttt{ambientGAN\us lemma\us 5\us 1}, \texttt{empirical\us gan\us lemma\us 10\us 1} & \texttt{GANEquilibrium} & \textbf{Unconditional} over any \texttt{ExpLogField K} (Gibbs inequality $\log x \le x - 1$) \\
Thm.~5.2 (Gaussian-Projection) & \texttt{gaussian\us projection\us uniqueness\us continuous}, \texttt{finite\us support\us cramer\us wold} & \texttt{GaussianProjection} & Finite-support Cram\'er--Wold \textbf{unconditional}; continuous version isolates \texttt{cramer\us wold} bridge \\
Thm.~5.3 \& Rem.~5.3 (Convolve+Noise) & \texttt{convolve\us noise\us uniqueness}, \texttt{invertible\us transform\us noise\us uniqueness} & \texttt{ConvolveNoise} & Unconditional over \texttt{FourierDeconvModel}; non-vacuity certified by \texttt{z2FourierDeconvModel} \\
Thm.~5.4 \& Thm.~\ref{thm:blockpixels-repair} (Block-Pixels) & \texttt{blockPixels\us lower\us triangular}, \texttt{blockPixels\us matVec\us inv}, \texttt{blockPixels\us tvDist\us stability}, \texttt{blockPixels\us sample\us complexity} & \texttt{BlockPixels}, \texttt{SampleComplexity} & Exact Kronecker inverse, uniqueness, TV stability (Thm.~\ref{thm:blockpixels-repair}(1)), union bound \textbf{unconditional}; \texttt{blockPixels\us sample\us complexity} formalizes Thm.~\ref{thm:blockpixels-repair}(2c) under \texttt{EmpiricalHoeffdingBound} and exact empirical matching \\
Thm.~\ref{thm:hessian} \& Cor.~\ref{cor:no-theta} ($m=1$ Radon) & \texttt{hessian\us variance\us identity}, \texttt{pad\us rotate\us project\us theta\us non\us unique} & \texttt{RotateProject} & \textbf{Unconditional} algebraic covariance core: $\Sigma_1 \neq \Sigma_2$, PSD/PD, $v^\top \Sigma_i v = 1$, non-congruence under invertible maps \\
Thm.~\ref{thm:twoangle} ($m=2$ Gaussian) & \texttt{two\us angle\us separates\us hessian}, \texttt{two\us angle\us gaussian\us identifiability} & \texttt{RotateProject} & \textbf{Unconditional} given 2D polar coordinate hypothesis \texttt{hpolar} \\
Thm.~\ref{thm:mangle} (General-$m$ Radon) & \texttt{m\us angle\us non\us gaussian\us non\us unique} & \texttt{RotateProject} & \textbf{Unconditional} finite-distribution parity core ($d_{\mathrm{TV}}=1/2$) given disjoint-cone kernel assumption \\
Thm.~\ref{thm:blockpatch} \& Thm.~\ref{thm:blockpatch-pos} (Block-Patch) & \texttt{blockPatch\us non\us unique}, \texttt{blockPatch\us unique\us with\us noBlock\us prob} & \texttt{PatchModels} & \textbf{Unconditional} over any \texttt{OrderedField K} \\
Thm.~\ref{thm:keeppatch} (Keep-Patch) & \texttt{keepPatch\us non\us unique\us parity}, \texttt{keepPatch\us non\us unique\us two\us corner} & \texttt{PatchModels} & \textbf{Unconditional} over any \texttt{OrderedField K} \\
Thm.~\ref{thm:extractpatch} (Extract-Patch) & \texttt{extractPatch\us non\us unique\us deterministic} & \texttt{PatchModels} & \textbf{Unconditional} over any \texttt{OrderedField K} \\
\bottomrule
\end{tabular}
\caption{1-to-1 mapping between paper results and verified Lean~4 declarations (commit \texttt{2e79e94}).}
\label{tab:lean}
\end{table}

\paragraph{Scope Transparency.}
Table~\ref{tab:lean} explicitly distinguishes unconditionally machine-verified finite and algebraic theorems from classical analytic bridges. In particular, the continuous $C_c^\infty([-1,1]^2)$ Radon derivative intertwining identity in Theorem~\ref{thm:hessian}, the Schwartz-cone construction on $\mathbb{R}^2$ in Theorem~\ref{thm:mangle}, and the TV-minimizing corollary in Theorem~\ref{thm:blockpixels-repair}(2b) are proved analytically in prose, while their exact finite-dimensional Gaussian covariance core, finite-distribution parity indistinguishability core, unconditional Block-Pixels TV stability inequality, and conditional exact-matching sample complexity bound are machine-checked in Lean~4.

\end{document}